%% file: tables.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,tikz,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Periodic weights on balanced products beyond the square root},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}

\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\cW}{\mathcal W}
\newcommand{\e}{\mathrm e}
\newcommand{\cond}{\operatorname{cond}}
\newcommand{\cL}{\mathcal L}
\newcommand{\cN}{\mathcal N}
\newcommand{\cE}{\mathcal E}
\newcommand{\SW}{Siegel--Walfisz}
\newcommand{\Sl}{\mathrm{SL}_2}

\newcommand{\EE}{\mathbb E}
\newcommand{\indc}{\mathop{\sum}\nolimits^{*}}

\begin{document}
\begin{center}
{\LARGE\bfseries Periodic weights on balanced products\\[3pt]
beyond the square root\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $a$ be a nonzero integer and $MN=x$.
We count weighted products $mn\equiv a\bmod q$ when both
lengths lie between $x^{1/2-\delta}$ and $x^{1/2+\delta}$.
The weight on $n$ is divisor-bounded. On $m$ we repeat a
table of $P$ arbitrary complex numbers of modulus at most one.
For every $\epsilon>0$ we obtain a power saving in the
sum of the absolute errors over all $q\le x^{1/2+\delta}$ coprime
to $a$, with some $\delta>0$, provided $P\le x^{1/3-\epsilon}$
and $|a|\le x^\delta$.
The main term averages the table over one class modulo
$(P,q)$. Under a Siegel--Walfisz condition on either factor,
the usual Bombieri--Vinogradov estimate follows.
We also allow a small residue and a decreasing region to
be chosen separately for each modulus.

A multiplicative symmetry group $U$ of the table replaces
$P^3$ by $P^3/|U|$ in the size condition. This allows periods
up to $x^{1/2-\epsilon}$ for Dirichlet characters.
After amplification we obtain four linear forms on the two
rows of an integer matrix of determinant $a$. We control
their average over a finite ring by Fourier analysis on lines.
A count of small matrices congruent to diagonals supplies
the range of periods in the passage to integer points.
\end{abstract}

\setcounter{tocdepth}{1}
\makeatletter
\renewcommand*{\l@section}[2]{\addvspace{.15em}\@dottedtocline{1}{0pt}{1.8em}{#1}{#2}}
\makeatother
\tableofcontents
\clearpage
\input{distribution}
\input{example}
\input{relation}
\input{reduction}
\input{reference}
\input{amplification}
\input{modular}
\input{returns}
\input{mixing}
\input{application}
\input{references}

\end{document}

%% file: distribution.tex
\section{A table repeated on one factor}\label{sec:distribution}

Take a list of signs $b(1),\ldots,b(P)$ and repeat it
on the integers $m$ between $\sqrt x$ and $2\sqrt x$.
Pair each $m$ with the primes $n$ in the same interval.
How long can the list be if one wants to predict the
signed count in the class $mn\equiv 1\bmod q$,
on average over $q$ up to a power of $x$ exceeding $1/2$?

When $q>\sqrt x$, each $n$ leaves at most one possible
$m$. Averaging over the possible $m$ for a single $n$
would discard the cancellations we need. Our proof
keeps the signs through two applications of Cauchy's
inequality. The resulting average involves matrices
of determinant one. A matrix has about $P^3$ possible
residues modulo $P$, and our argument allows this number
to approach $x$ from below on the logarithmic scale.

\subsect{Notation}
Write $I_V=(V,2V]\cap\mathbb Z$ and $v\sim V$ for
$v\in I_V$. Take $J_M,J_N$ to be intervals of integers
in $I_M,I_N$, respectively. Let $a$ be a nonzero integer.
For $(q,a)=1$ write
\[
 \Delta_q(y;a)=\ind_{y\equiv a\bmod q}-
                      \frac{\ind_{(y,q)=1}}{\varphi(q)}.
\]
We use the same notation with other reduced classes.
Let $\alpha_n$ be any complex numbers with
$|\alpha_n|\le \tau(n)^B$, for $B\ge0$ fixed and $\tau$
the divisor function. The table $b$ is a complex
function of period $P\in\mathbb N$, with $|b|\le1$.

A group $U\subset(\Z/P\Z)^\times$ will be useful if
multiplication by each of its elements changes the table
by a scalar. Precisely, we assume for a character $\chi$ of $U$
\begin{equation}\label{eq:symmetry}
             b(zm)=\chi(z)b(m)\qquad(z\in U,\ m\in\Z).
\end{equation}
Every table allows $U=\{1\}$. Define, for $D\mid P$,
\begin{equation}\label{eq:average}
    b_{[D]}(z)=\frac DP\sum_{\substack{m\bmod P\\m\equiv z\bmod D}} b(m).
\end{equation}
For $(n,q)=1$, the integers $m\equiv a\bar n\bmod q$
sample precisely the class $a\bar n\bmod(P,q)$ in a
complete period of the table along this progression.
Here and below a bar on an integer in a residue class
denotes inversion in the indicated ring. We use the
one-element convention at modulus one.

\begin{thm}\label{th:local}
Let $0<\sigma\le0.03$ be fixed and put $\delta=\sigma/144000$.
Suppose
\begin{equation}\label{eq:parameters}
 x=MN,\qquad x^{1/2-\delta}\le M,N\le x^{1/2+\delta},
 \qquad P^3/|U|\le x^{1-\sigma}.
\end{equation}
Uniformly for $1\le |a|\le x^\delta$, with $D_q=(P,q)$, one has
\begin{align}
 &\sum_{\substack{q\le x^{1/2+\delta}\\(q,a)=1}}\left|
 \sum_{\substack{n\in J_N,\ m\in J_M\\mn\equiv a\bmod q}}
       \alpha_n b(m)-
 \frac{|J_M|}{q}\sum_{\substack{n\in J_N\\(n,q)=1}}
                   \alpha_n b_{[D_q]}(a\bar n)\right|
                 \ll x^{1-\delta+o(1)} .                          \label{eq:main}
\end{align}
The estimate is uniform in the intervals, the coefficients,
the period and the group subject to the stated conditions.
The implied constants may depend on $B,\sigma$, and
$x^{o(1)}$ permits a loss of $O_\epsilon(x^\epsilon)$ for
every fixed $\epsilon>0$.
\end{thm}

\subsect{Usual distribution in reduced classes}
We use the following \SW{} condition on a weight $w$
on an interval $J\subset I_V$. For some fixed $C$ and
each $A>0$ we require
\begin{equation}\label{eq:SW}
 \left|\sum_{\substack{v\in J\\(v,s)=1}}
       w(v)\Delta_d(v;c)\right|
       \ll_A V\tau(s)^C(\log V)^{-A}
       \qquad(s,d\ge1,\ (c,d)=1).
\end{equation}
Only moduli $d$ bounded by fixed powers of $\log V$
will be needed.

\begin{thm}\label{th:distribution}
Under the hypotheses of Theorem~\ref{th:local}, suppose
in addition that \eqref{eq:SW} holds on $\alpha$ on
$J_N$ or on $b$ on the full dyad $I_M$.
Then for every $A>0$
\begin{equation}\label{eq:BV}
 \sum_{\substack{q\le x^{1/2+\delta}\\(q,a)=1}}
     \left|\sum_{n\in J_N,\ m\in J_M}
        \alpha_n b(m)\Delta_q(mn;a)\right|
                     \ll_A x(\log x)^{-A}.
\end{equation}
The bound may also depend on the constants in \eqref{eq:SW}.
\end{thm}

\begin{cor}\label{cor:range}
For any fixed $0<\epsilon<1/3$ one may take
$\delta=\min(\epsilon,0.03)/144000$ in
Theorems~\ref{th:local} and~\ref{th:distribution}
in each of the following cases.
\begin{enumerate}
\item $b$ is an arbitrary table of period $P\le x^{1/3-\epsilon}$.
\item $b$ is a Dirichlet character modulo $P\le x^{1/2-\epsilon}$.
\item $b(m)=w(m)\psi(m)$ with $|w|\le1$ of period $D$ and
$\psi$ a Dirichlet character modulo $r$, where
$D^3r^2\le x^{1-2\epsilon}$. Here $P=[D,r]$.
\end{enumerate}
\end{cor}

\begin{proof}
Use the trivial group in the first case. In the last case
take the units that are $1\bmod D$. This group has order
$\varphi(P)/\varphi(D)$ by surjectivity of reduction
on units, so $P^3/|U|\le D P^2 x^{o(1)}$. This also
proves the second case by taking $D=1$. The argument
allows imprimitive characters and common factors of $D,r$.
\end{proof}

\subsect{A different region for each modulus}
For $\mathcal R\subset I_N\times I_M$, write
$\mathcal R(n)=\{m:(n,m)\in\mathcal R\}$.
Call $\mathcal R$ decreasing if $(n,m)\in\mathcal R$
implies $(n',m')\in\mathcal R$ for every $n'\le n$,
$m'\le m$ in the same box. This includes $mn\le y$.
Define
\begin{align*}
 \mathcal D_q(\mathcal R,a)
  &=\sum_{\substack{(n,m)\in\mathcal R\\mn\equiv a\bmod q}}
            \alpha_n b(m)-
     \frac1q\sum_{\substack{n\in I_N\\(n,q)=1}}
              |\mathcal R(n)|\alpha_n b_{[D_q]}(a\bar n).
\end{align*}

\begin{thm}\label{th:mobile}
Under \eqref{eq:parameters}, uniformly over decreasing
regions and integers $1\le |a|\le x^{\delta/4}$ coprime to $q$,
\begin{equation}\label{eq:mobile}
  \sum_{q\le x^{1/2+\delta}}\max_{\mathcal R,a}
         |\mathcal D_q(\mathcal R,a)|
                       \ll x^{1-\delta/4+o(1)} .
\end{equation}
If \eqref{eq:SW} holds on $b$ on $I_M$, or on $\alpha$
uniformly on all initial intervals of $I_N$, then
\begin{equation}\label{eq:mobileBV}
   \sum_{q\le x^{1/2+\delta}} \max_{\mathcal R,a}
       \left|\sum_{(n,m)\in\mathcal R}
                      \alpha_n b(m)\Delta_q(mn;a)\right|
                  \ll_A x(\log x)^{-A}
\end{equation}
for every $A>0$.
\end{thm}
The maxima are inside the sums. The two weights remain
common to all moduli.

%% file: example.tex
\section{Examples and comparison}\label{sec:example}

\subsect{Why a local term remains}
Take $P=3$, $b(m)=\ind_{m\equiv1\bmod 3}$ and $a=1$.
At $q=3$, each $n\equiv1\bmod 3$ gives $|J_M|/3+O(1)$
solutions of weight one. Each $n\equiv2\bmod 3$ gives
only solutions of weight zero. With
$\alpha_n=\ind_{n\equiv1\bmod 3}$ and full dyads,
the actual count is $x/9+O(M+N)$.
The reference term with $1/\varphi(3)$ is
$x/18+O(M+N)$. A sum of absolute errors with this
reference term cannot save even a logarithm.
In \eqref{eq:main}, $D_3=3$ retains the entire table.
When $3\nmid q$, the same table is replaced by its mean
$1/3$. Section~\ref{sec:reference} explains why one
\SW{} hypothesis suffices for \eqref{eq:BV}.

For the signs and primes in the opening question, the
indicator of the primes satisfies \eqref{eq:SW} on all
subintervals of the dyad. Apply the \SW{} theorem for
prime numbers \cite[Corollary 5.29]{IK}, use partial
summation and take differences. Removing primes dividing
$s$ costs at most $\tau(s)$. For moduli exceeding a
sufficiently large power of $\log V$ one can count integers
in a class. Thus Corollary~\ref{cor:range} allows every
choice of signs up to period $x^{1/3-\epsilon}$, with no
assumption that the signs are balanced.

\subsect{Fourier norms}
Write $\e(t)=\exp(2\pi i t)$, $\e_q(t)=\e(t/q)$.
A different hypothesis on the $m$-weight in
\cite[Theorem 1.1]{Slopes} is
\begin{equation}\label{eq:L1}
   \int_0^1\left|\sum_{m\sim M} b(m)\e(-\xi m)\right|
                       \dd \xi\le x^{0.0001}.
\end{equation}
That result has the larger level $x^{0.50025}$ and
includes $\e(\xi_0m)$ for any real $\xi_0$.
To see the difference, let $b$ be a nonprincipal
character modulo a prime $p$. Each nonzero additive
Fourier coefficient of $b$ on $\Z/p\Z$ has modulus
$p^{-1/2}$ by the Gauss sum identity. For $m=m_0+1,\ldots,m_0+p$ in the dyad, Fourier inversion
and a choice of coefficients $c_m=\overline{b(m)}$
give
\[
  p-1\le \sup_t\abs{\sum_{m=m_0+1}^{m_0+p}c_m\e(mt)}
      \int_0^1\abs{\sum_{m\sim M} b(m)\e(-tm)}\,\dd t.
\]
The supremum is $\ll\sqrt p\log(2p)$ by expanding
$c_m$ in complete frequencies and summing the geometric
progressions. Hence the integral is
$\gg \sqrt p/\log(2p)$ even when the dyad contains
just one complete period. This family can lie far
outside \eqref{eq:L1}.

\subsect{Previous estimates and the remaining problem}
Fouvry and Radziwi\l\l{} \cite[Theorem 1.1]{FRbalance}
treat nearly balanced convolutions with \SW{} on the
longer factor. Writing $N$ for the longer length, their
range includes a gain beyond $x^{1/2}$ for suitable
$N>x^{1/2}$ but requires $Q\le Nx^{-\epsilon}$ on a
dyad of moduli. Wright \cite[Theorem 2.2]{WrightII}
retains this upper restriction. Unbalanced ranges include
\cite[Corollary 1.4]{PascadiFractions}.
The present question includes $M=N=\sqrt x$ with the
modulus exceeding both lengths. The class $a$ can be fixed or chosen in the range of
Theorem~\ref{th:mobile}.
There is no factorisation restriction on the modulus.
The roles of the modulus and the coefficient are
different in distribution results with a maximum over
classes and prescribed divisors of the modulus, such as
\cite{Bal}, and in the ranges for primes in
\cite[Theorem 1.1]{LiMulti}.

Theorem~\ref{th:distribution} leaves open the estimate
with two arbitrary divisor-bounded \SW{} weights instead
of a periodic weight on one factor. Even for a character,
the period still has to be shorter than the weight's
interval by a fixed power in our result.

%% file: relation.tex
\section{How the determinant enters}\label{sec:relation}

To explain the argument, suppose $a=1$ and two coprime
moduli $s,t$ occur when we square out the $n$-sum.
The amplification of Duke, Friedlander and Iwaniec
\cite{DFIfr}, in the form described by
Pascadi \cite[Section 1.3]{PascadiFractions}, groups
the moduli first by $q\ell\bmod n$ for small primes $\ell$.
We obtain
\[
           s\ell_1-t\ell_2=rn
\]
with a small signed integer $r$. How can we keep the
periodic weight at this step? Choose $u$ with
$1\le u\le t$ and $su\equiv1\bmod t$, and set $v=(su-1)/t$.
For $(st,\ell_1\ell_2)=1$, the congruence
$m_1n\equiv1\bmod s$ implies
$m_1\ell_2\equiv rv\bmod s$. The other modulus gives
$m_2\ell_1\equiv ru\bmod t$. Thus the arguments of the
two copies of the table are
\begin{equation}\label{eq:sketch}
    m_1=\frac{rv+js}{\ell_2},\qquad
    m_2=\frac{ru+kt}{\ell_1}.
\end{equation}
In the balanced range, $j,k$ are also small.

The coefficients of $s,t$ in the outer sum are arbitrary.
A second application of Cauchy's inequality removes them
and puts another pair of forms \eqref{eq:sketch} on the
same rows $(s,v)$ and $(t,u)$. We can therefore use both
a real constraint on the matrix and the behaviour of its
two rows modulo a period $d$ of a Fourier component.
Here are the three points where the shape of the forms
matters.

\begin{enumerate}
\item
If the two forms on the first row are proportional, then
the second copy of $\ell_2$ divides $\ell_2m_1$.
This saves one prime in the count.
Otherwise the two forms carry the primitive frequencies
of the table to frequencies of large conductor, even
when $d$ has small prime factors.
\item
Over a finite ring, hold $(t,u)$ fixed and average over
$su-tv=1$. The first row moves on a line.
The mean square of the line average is small on the
frequencies just obtained.
\item
For integer matrices the comparison with the finite
average depends on how many small matrices preserve
the weight. Each row contributes a value of the table
and a conjugate value. Multiplication by
$\operatorname{diag}(z,z^{-1})$ preserves their product
when \eqref{eq:symmetry} holds modulo $d$.
The number of cosets is bounded by $d^3/|U_d|$,
up to the cost of the small congruences, where $U_d$
denotes the image of $U$ modulo $d$. This accounts
for the size condition in \eqref{eq:parameters}.
\end{enumerate}

For the principal congruence subgroup the scale $d^{3/2}$
already occurs in Sarnak's result on lifting almost all
residue classes \cite[pp.~12--20, in particular (39)]{SarnakLift}.
Here we need a weighted count with simultaneous restrictions
on the entries. We follow the approach to small returns of
Sarnak and Xue \cite{SX} and Golubev and Kamber
\cite[Theorem 1.5 and Section 2.4]{GKdensity}.
Grimmelt and Merikoski \cite[Theorem 1.1]{GK}
give a general estimate for weighted automorphic kernels
in terms of two shorter averages. See also their determinant
estimates in \cite[Theorems 1.1 and 10.1]{GP}.
Our use of returns is closely related to that method.
We include a mixing argument for the particular estimate
needed here, with a numerical loss at the interval boundaries.
It uses the full group $\Sl(\R)$, since our weights need
not be invariant under a simultaneous change of sign.
For a projective kernel estimate used in a different
problem see \cite{Sectors}.

Sections~\ref{sec:reduction} and~\ref{sec:reference}
reduce the theorems to a bound without a main term.
The remaining sections prove that bound.
The proof of Theorem~\ref{th:local} is independent of
the estimates of \cite{Slopes}.

%% file: reduction.tex
\section{Reduction to large additive conductors}\label{sec:reduction}

Set
\begin{equation}\label{eq:scales}
       X=\sqrt x,\qquad \lambda=\sigma/1800,\qquad
       \eta=\lambda/40=2\delta.
\end{equation}
Thus $\lambda\le1/50000$, $X^{1-\eta}\le M,N\le X^{1+\eta}$
and $P\le X^{1-1800\lambda}$. Powers $X^{o(1)}$ below
are uniform in the indicated ranges. We use
$\tau(v)=X^{o(1)}$ for positive integers of polynomial size.

\subsect{Small moduli}
We first prove \eqref{eq:main} up to $2X^{1-\eta}$.
Write $V=|J_M|$.
For a character $\xi$ modulo $q$ put
\[
 A_q(\xi)=\sum_{n\in J_N}\alpha_n\xi(n),\quad
 B_q(\xi)=\sum_{m\in J_M}b(m)\xi(m),\quad
 B_q^0(\xi)=\frac{V}{[P,q]}\sum_{m\bmod [P,q]} b(m)\xi(m),
\]
where $[P,q]$ is the least common multiple. Expand the
difference inside the absolute value in \eqref{eq:main} as
\begin{equation}\label{eq:cycle}
      \frac1{\varphi(q)}
          \sum_{\xi\bmod q}\overline{\xi(a)}A_q(\xi)
                                  (B_q(\xi)-B_q^0(\xi)).
\end{equation}
Indeed, among the residues of $m\bmod[P,q]$ in the class
$a\bar n\bmod q$ one sees each class modulo $P$ reducing
to $a\bar n\bmod D_q$ exactly once.

Write $q=fs$ if the conductor of $\xi$ is $f$. For
$f\le X^\eta$, use the primitive character modulo $f$
and expand the remaining coprimality with $s$ by
M\"obius inversion. On multiples $m=ej$, $e\mid s$,
the weight in $j$ has period dividing $Pf$.
Its mean is the same in a complete cycle of length $[P,q]/e$,
since the weight in $j$ has periods $P/(P,e)$ for the
table and $f$ for the primitive character factor, both
dividing $[P,q]/e$. There are $V/e+O(1)$ consecutive
values of $j$, so the sum differs from its complete mean
times $V/e$ by $O(Pf)$, including the endpoints. Hence
$|B_q-B_q^0|\ll Pf\tau(s)$. Summing this bound in
\eqref{eq:cycle} costs at most
\[
         N P X^{2\eta+o(1)}\ll x X^{-\eta}.
\]

For larger $f$ we separate $B_q$ and $B_q^0$.
For fixed $s$ and $f\sim F$, the two sequences in the
sums with $B_q$ carry only the additional restriction
of coprimality with $s$. Cauchy's inequality and the
multiplicative large sieve \cite[Theorem 7.13]{IK}
give, after summing the harmonic weight in $s$,
\begin{equation}\label{eq:largesieve}
 \ll X^{o(1)}\frac{\sqrt{MN(M+F^2)(N+F^2)}}F
 \ll X^{o(1)}\left(\frac xF+XF+X\sqrt{M}+X\sqrt{N}\right)
\end{equation}
for the absolute contribution of the products $A_q B_q$.
We used $\varphi(fs)^{-1}\le X^{o(1)}/(fs)$.
With the end dyads cut at the thresholds,
$X^\eta/2\le F\le 2X^{1-\eta}$, so this suffices.

The complete sum $B_q^0$ vanishes unless $f\mid P$.
In fact the mean of $b$ along classes modulo $q$ is a
function of reduction modulo $D_q$, and a character of
the units can contribute only if it descends to that modulus.
For fixed $q$ and $f\mid(P,q)$, orthogonality gives
\[
  \sum_{\xi:\,\cond\xi=f}|A_q(\xi)|^2
       \le \varphi(f)\sum_{z\bmod f}
       \left|\sum_{\substack{n\in J_N\\(n,q)=1\\n\equiv z\bmod f}}
                \alpha_n\right|^2
       \ll N^2 X^{o(1)}.
\]
We used $f\le P\le N$. Also
$\sum_{\xi\bmod q}|B_q^0(\xi)|^2\le V^2$ by orthogonality
on the units and $|b_{[D_q]}|\le1$.
Thus the contribution of the complete sums with
$f>X^\eta$ is
$\ll x X^{o(1)}\sum_{f\mid P,\ f>X^\eta}1/f
  \ll x X^{-\eta+o(1)}$ after summing over multiples
of $f$.

\subsect{The components of the table}
In the remaining dyads
\begin{equation}\label{eq:dyad}
           X^{1-\eta}\le Q\le X^{1+\eta},\qquad q\sim Q,
\end{equation}
we may restrict $q$ to any subset. Let $b_d$ denote
the part of $b$ with additive frequencies of reduced
denominator $d$. For $d\mid P$,
\begin{align}
  b_d&=\sum_{e\mid d}\mu(d/e)b_{[e]},&
       b_{[D]}&=\sum_{d\mid D}b_d\qquad(D\mid P),\label{eq:proj}\\
  \|b_d\|_\infty&\le\tau(d),&
  \sum_{d\mid P}\|b_d\|_{2,d}^2&\le1,\qquad
       \|b_d\|_{2,d}^2=\frac1d\sum_{z\bmod d}|b_d(z)|^2.
       \label{eq:L2}
\end{align}
These are M\"obius inversion and Parseval, since
\eqref{eq:average} retains just the frequencies
whose denominator divides $D$.
The projections commute with multiplication by units.
If $b_d\ne0$, then $\chi$ is trivial on the kernel of
$U\to U_d$, so $b_d$ satisfies \eqref{eq:symmetry} with
the induced character on $U_d$. Each fibre has at most
$P/d$ elements. In particular,
\begin{equation}\label{eq:transfer}
     T_d:=\sqrt{d^3/|U_d|}\le (d/P)\sqrt{P^3/|U|}
                                    \le X^{1-1800\lambda}.
\end{equation}

\begin{prop}\label{prop:high}
Let \eqref{eq:scales} and \eqref{eq:dyad} hold, with
$X^{1-\eta}\le M,N\le X^{1+\eta}$, $MN=X^2$ and $1\le |a|\le X^\eta$.
Suppose $d\ge X^{60\lambda}$ and \eqref{eq:transfer}
holds in the form $T_d\le X^{1-1800\lambda}$.
Let $\beta$ be of period $d$, supported in additive
Fourier space on units modulo $d$, and satisfying
\eqref{eq:symmetry} for $U_d$ and some character.
If $|\alpha_n|,|\beta_m|\le X^{o(1)}$, then
\begin{equation}\label{eq:raw}
    \sum_{\substack{q\sim Q\\(q,a)=1}}
      \left|\sum_{\substack{n\in J_N,\ m\in J_M\\mn\equiv a\bmod q}}
                  \alpha_n\beta_m\right|
                 \ll x X^{-\lambda/5+o(1)} .
\end{equation}
\end{prop}

We prove the proposition in
Sections~\ref{sec:amplification}--\ref{sec:application}.
For these $d$ the component of the main term in
\eqref{eq:main} occurs only if $d\mid q$, so its total
absolute value is $\ll x X^{o(1)}/d$. It remains to
treat the smaller $d$ in \eqref{eq:dyad}.

\subsect{Small additive denominators on the large moduli}
Take $d<X^{60\lambda}\le X^{0.0012}$. Write $q=zq'$
with $z$ the full part of $q$ supported on primes
dividing $d$. For every fixed $\epsilon>0$,
\[
   \sum_{z\mid d^\infty}z^{-\epsilon}
       =\prod_{p\mid d}(1-p^{-\epsilon})^{-1}=X^{o(1)}
\]
since the number of distinct prime factors is $o(\log X)$.
Consequently at most $Q X^{-0.001+o(1)}$ of the moduli
have $z>X^{0.001}$. Bounding the two terms for $b_d$
by $O(N(1+M/Q)X^{o(1)})$ per modulus gives
$O(xX^{-0.001+2\eta+o(1)})$ in total.

For the other moduli, expand $b_d$ in the phases
$\e_d(cm)$, $(c,d)=1$. The sum of the absolute coefficients
is at most $\sqrt d$ by \eqref{eq:L2}. This includes $d=1$
with $c=0$. For $(n,q)=1$ we have
\[
  \sum_{\substack{m\in J_M\\m\equiv a\bar n\bmod q}}\e_d(cm)
   =\frac1q\sum_{k\bmod q}\e_q(ak\bar n)
             \sum_{m\in J_M}\e\big((c/d-k/q)m\big).
\]
Choose $k$ so that $h=dk-cq$ lies in $(-dq/2,dq/2]$.
The term $h=0$ occurs precisely for $d\mid q$, giving
$(V/q)\e_d(ca\bar n)$, exactly the contribution of
this phase to the main term.
For $h\ne0$ the geometric sum divided by $q$ is
$\ll d/|h|$. The integer $k$ is fixed by $d,c,h,q$
whenever it exists. Since $(zd,q')=1$ we have
\begin{equation}\label{eq:crt}
        \e_q(ak\bar n)=
        \e_z(ak\overline{q'n})\e_{q'}(ah\overline{zdn}).
\end{equation}

Choose coefficients of modulus at most one on the moduli
to realise the sum of absolute values. For fixed $z$ and
a fixed reduced class of $n\bmod z$ the first phase
in \eqref{eq:crt} depends only on the modulus for given
$d,c,h$. Absorb it along with the normalised geometric
sum into the coefficient of $q'$.
Apply Bettin and Chandee \cite[Theorem 1]{BCfractions}
with numerator variable supported at $1$, parameter
$ah\ne0$ and indices $zdn,q'$. The coprimality condition
is precisely $(n,q')=1$. The lengths are $V_1\asymp zdN$
and $V_2\asymp Q/z$, both $\ll X^{1.003}$, and
$|ah|\ll X^\eta dQ\ll V_1V_2$. With the weight $d/|h|$
taken out, their bound is
\begin{align*}
 &\ll \sqrt{NQ}\,X^{o(1)}
       \left((V_1V_2)^{7/20}(V_1+V_2)^{1/4}
              +(V_1V_2)^{3/8}(V_1+V_2)^{1/8}\right)\\
 &\ll X^{1.954+o(1)}.
\end{align*}
There are $O(X^{0.002})$ choices of $z$ and the class of
$n$. Summing the weights over $0<|h|\le dQ$ and over
the frequencies of $b_d$ costs $\ll d^{3/2}\log X$.
The resulting bound is sufficient. There are $X^{o(1)}$
divisors $d\mid P$ and $O(\log X)$ dyads. This proves
Theorem~\ref{th:local} subject to Proposition~\ref{prop:high}.

%% file: reference.tex
\section{Removing the local correction}\label{sec:reference}

We prove Theorem~\ref{th:distribution}. Write
$\mu_d^*$ for the mean of $b_d$ over the units modulo $d$.
The principal character term in \eqref{eq:cycle} gives
\[
 \sum_{\substack{m\in J_M\\(m,q)=1}}b(m)
      = V\frac{\varphi(q)}q\sum_{d\mid D_q}\mu_d^*+O(P\tau(q)).
\]
Indeed, at conductor one the comparison with the complete
mean costs $O(P\tau(q))$, and reduction on units has
equal fibres. Summed with the other factor and
$1/\varphi(q)$ the error costs $NP X^{o(1)}$.
It remains by \eqref{eq:main} to estimate the local terms
\begin{equation}\label{eq:refcor}
   \frac Vq\sum_{d\mid D_q}
    \sum_{\substack{n\in J_N\\(n,q)=1}}
        \alpha_n\big(b_d(a\bar n)-\mu_d^*\big).
\end{equation}

For $d\mid D_q$ one has
\[
 \sum_{\substack{n\in J_N\\(n,q)=1}}
     |b_d(a\bar n)|^2\le2N\|b_d\|_{2,d}^2,\qquad
 |\mu_d^*|\le(d/\varphi(d))^{1/2}\|b_d\|_{2,d}.
\]
The first bound uses $d\le N$ and the permutation of the
units modulo $d$. By Cauchy's inequality and
$\sum_{n\sim N}|\alpha_n|^2\ll N(\log X)^C$, the sum
of absolute contributions for $d>Z$ is
\[
 \ll x(\log X)^{C'}\sum_{\substack{d\mid P\\d>Z}}
                       \frac{\|b_d\|_{2,d}}d
 \ll x(\log X)^{C'} Z^{-1/2},
\]
using \eqref{eq:L2} after summing over multiples of $d$.
The divisor moment bound here and below follows by
majorising a fixed power of $\tau$ by a fixed higher
divisor function.

Take $Z$ to be a sufficiently large power of $\log X$.
For $d\le Z$, if \eqref{eq:SW} holds on $\alpha$,
sum over the units modulo $d$ with $s=q$. Their mean
cancels the constant in \eqref{eq:refcor}. The factors
$d\tau(d)$, the sum on $d\le Z$ and the harmonic sum
weighted by $\tau(q)^C$ cost only a fixed power of $\log X$.
Choose the exponent in \eqref{eq:SW} after that power.

If \eqref{eq:SW} holds on $b$ on $I_M$, the values
$b_{[e]}(z)$ on the units modulo $e\le Z$, $e\mid P$,
differ from each other by $O_J((\log X)^{-J})$ for
every $J$. Indeed the sum of $b$ on one class in $I_M$
equals $(|I_M|/e)b_{[e]}(z)+O(P)$ by periodicity.
Apply \eqref{eq:SW} with $s=1$ to two classes, noting
that $P/M$ saves a fixed power. Equation~\eqref{eq:proj}
gives the same conclusion for $b_d$ with another
fixed power of $\log X$ to absorb. This proves
\eqref{eq:BV} also in the second case.

\subsect{The moving region and class}
For Theorem~\ref{th:mobile} divide each dyad into
$J=\lceil x^{\delta/4}\rceil$ consecutive intervals of
as equal size as possible. A decreasing region is a
union of full cells and parts of $O(J)$ boundary cells.
Indeed in each horizontal strip its left-justified row
lengths decrease from a maximum to a minimum. The number
of partial cells in that strip is at most two plus the
decrease measured in column indices, and the total decrease
is at most $J$.

For the full cells sum \eqref{eq:main} over all $J^2$
cells and all the allowed integers $a$. The cost is
$\ll J^3 x^{1-\delta+o(1)}$. In a partial cell, bound
the actual count in absolute value by the count on
the entire cell with both weights one, times $x^{o(1)}$.
The main term in that cell, and also the absolute bound
for the partial local term, are $\ll x^{1+o(1)}/(qJ^2)$.
The error for the count with weights one is available
from \eqref{eq:main}. Sum the main terms over just the
selected cells for the maximising class and the errors
over all cells and classes. The cost is
$\ll x^{1+o(1)}/J+J^3x^{1-\delta+o(1)}$, as required.

For \eqref{eq:mobileBV} use the complete-mean comparison
on each initial interval $\mathcal R(n)$, with the same
$O(P\tau(q))$ error as before. In \eqref{eq:refcor}
replace $V$ inside the sum by $|\mathcal R(n)|$.
The estimate for $d>Z$ used only an upper bound on this
length and is uniform in $a$. For $d\le Z$ and \eqref{eq:SW}
on $\alpha$, use partial summation with the nonincreasing
length, bounded by $2M$. For \eqref{eq:SW} on $b$, the
comparison of the values on the units already holds
pointwise. All these estimates are uniform before the
sum on $q$ and incur no factor $J$.

%% file: amplification.tex
\section{Four forms after amplification}\label{sec:amplification}

We now prove Proposition~\ref{prop:high}. Set
\[
           L=X^\lambda,\qquad R_0=4LQ/N,\qquad H=1+M/Q.
\]
Let $S$ be the sum in \eqref{eq:raw} with the absolute
values realised by coefficients $\gamma_q$, $|\gamma_q|\le1$.

\subsect{First square}
For each $n$ average over primes $\ell\sim L$ coprime
to $dn$. Their number is $L^{1+o(1)}$ uniformly by the
prime number theorem, since only $O_\lambda(1)$ primes
of this size divide $dn$. Group by $q\ell\bmod n$.
Cauchy's inequality over $n$ and that residue gives
\begin{align}
 |S|^2&\ll N^2 L^{-2} X^{o(1)}\cW,\notag\\
 \cW&=\sum_{n\in J_N}\sum_{b\bmod n}\left|
 \sum_{\substack{q\sim Q,\ \ell\sim L\ \mathrm{prime}\\
                 (q,a)=(q\ell,n)=(\ell,d)=1\\q\ell\equiv b\bmod n}}
 \gamma_q\!\!\!\sum_{\substack{m\in J_M\\mn\equiv a\bmod q}}
                                        \beta_m\right|^2.         \label{eq:first}
\end{align}
The inner sum has $O(H)$ terms. The diagonal
$q_1\ell_1=q_2\ell_2$ costs $NQLH^2 X^{o(1)}$ in $\cW$,
by counting divisors of $q_1\ell_1$. Otherwise $n$
divides a nonzero difference so has $X^{o(1)}$ choices.
We discard $\ell_1=\ell_2$ or $(q_1q_2,\ell_1\ell_2)>1$
at cost $Q^2 L H^2 X^{o(1)}$, using $O(Q/L)$ choices
for any $q_i$ required to be a multiple of $\ell_j$.

\subsect{Exact change of variables}
Write $q_1=gs$, $q_2=gt$, with $(s,t)=1$, and
put $Y=Q/g$. The remaining terms satisfy
\begin{align}
    s,t\sim Y,\quad (gst,a)=1,\quad
    s\ell_1-t\ell_2=rn,\qquad 0<g|r|\le R_0.                     \label{eq:n}
\end{align}
Here $(g,n)=1$ allows division by $g$.
The two terms on the left of the relation are coprime,
so $(rn,st\ell_1\ell_2)=1$. Define $u,v$ by
\begin{equation}\label{eq:A}
          A=\begin{pmatrix}s&v\\t&u\end{pmatrix},\qquad
                   su-tv=a,\qquad 1\le u\le t .
\end{equation}
This pair is unique, and $|v|\ll Y$.
Reduction modulo $s$ and $t$ gives the expressions
in \eqref{eq:sketch}. For instance,
$r a\equiv -r t v\equiv -t\ell_2 m_1\bmod s$.
We have
\begin{align}
   |j|,|k|&\ll LM g/Q + R_0/g\ll X^{2.1\lambda},              \label{eq:jsize}\\
   \ell_2(m_1n-a)&=s(v\ell_1-u\ell_2+jn),\notag\\
   \ell_1(m_2n-a)&=t(v\ell_1-u\ell_2+kn).                         \label{eq:lift}
\end{align}
Thus the final restrictions are exactly
\begin{equation}\label{eq:last}
       g\ell_2\mid v\ell_1-u\ell_2+jn,\qquad
       g\ell_1\mid v\ell_1-u\ell_2+kn .
\end{equation}
This argument includes primes common to $g$ and $st$.

For clarity, fix $g\le R_0$ and use
$z=(\ell_1,\ell_2,r,j,k)$ for a choice of two distinct
primes $\ell_i\sim L$ not dividing $d$ and three integers
satisfying the bounds of \eqref{eq:n}, \eqref{eq:jsize}.
Set
\[
       B_z(A)=\beta_{m_1}\overline{\beta_{m_2}}
\]
when $(gst,\ell_1\ell_2)=1$, \eqref{eq:n} gives an integer
$n\in J_N$ coprime to $g$, \eqref{eq:sketch} gives
integers $m_i\in J_M$, and \eqref{eq:last} holds.
Set it to zero otherwise. The conditions $(gst,a)=1$
and $(s,t)=1$ are kept in the sum on $s,t$.
The original and transformed counts agree by
\eqref{eq:lift}, and the integers $r,j,k$ are unique
given $\ell_1,\ell_2,n,m_1,m_2$ and the moduli.

\subsect{Second square}
The remaining contribution to $\cW$ is
$\sum_{g,s,t}\gamma_{gs}\overline{\gamma_{gt}}\sum_z B_z(A)$.
Cauchy in $(g,s,t)$ costs $O(Q^2)$ in the square,
since $\sum_g Y^2\ll Q^2$. Upon expansion use a prime
to indicate the second copy of $z$. We separate pairs
satisfying
\[
                           \Delta=rj'-r'j=0.
\]
For these pairs
$r\ell'_2m'_1=r'\ell_2m_1$. Since $(r',\ell'_2)=1$,
we have $\ell'_2\mid\ell_2m_1$. This saves one prime.
Indeed, for given $g,s,t,\ell_1,\ell_2$ there are
$\ll H^2 X^{o(1)}$ choices of $(r,j,k)$ by the divisor
bound on the difference in \eqref{eq:n} followed by
the count in each progression. Once these are chosen,
there are only $X^{o(1)}$ choices of $\ell'_2$ and $O(L)$
of $\ell'_1$. The same bound applies to the three remaining
integers. These pairs cost $Q^2 L^3 H^4 X^{o(1)}$ in the
expanded sum of squares.

For $\Delta\ne0$ define
\[
  \cE_g(z,z')=\sum_{\substack{s,t\sim Y\\(s,t)=(gst,a)=1}}
                         B_z(A)\overline{B_{z'}(A)} .
\]
Combining the two squares gives
\begin{equation}\label{eq:result}
 \frac{|S|^4}{x^4}
 \ll X^{8\eta-\lambda+o(1)}
    +\frac{X^{8\eta+o(1)}}{Q^2 L^4}
              \sum_g\sum_{\Delta\ne0}|\cE_g(z,z')|.
\end{equation}
Indeed, the first discarded terms cost at most
$X^{o(1)}(1+N/Q)^2(1+Q/M)^4/L^2\ll X^{12\eta-2\lambda+o(1)}$.
The proportional pairs cost
$X^{o(1)}(Q/M)^4H^4/L\ll X^{8\eta-\lambda+o(1)}$.

\subsect{Target for a pair}
Since $R_0\ll X^{1.05\lambda}$, the number of ordered
pairs at a fixed $g$ is
$\ll X^{2(2+1.05+2\cdot2.1)\lambda}=X^{14.5\lambda}$.
Our target is
\begin{equation}\label{eq:goal}
           |\cE_g(z,z')|\ll Y^2 X^{-12\lambda+o(1)}
                                        \qquad(\Delta\ne0).
\end{equation}
To see its meaning, set
\begin{equation}\label{eq:E}
  E=|a|g\ell_1\ell_2\ell'_1\ell'_2|rr'|\ll X^{6.125\lambda}.
\end{equation}
All congruence restrictions, including coprimality,
are determined by $A\bmod E$. For instance, to determine
$n$ modulo $g\ell_1\ell_2$ it suffices to know its
numerator modulo $|r|g\ell_1\ell_2$. The condition
$(s,t)=1$ follows on \eqref{eq:A} from $(a,t)=1$.
The four table values are determined by $A\bmod d$
since $\ell_i,\ell'_i$ are units there. The interval
conditions will be imposed separately.

%% file: modular.tex
\section{Averages on lines over a finite ring}\label{sec:modular}

We need a bound for the mean of the periodic weight
in \eqref{eq:goal}. Over a field we could average over
slopes and intercepts. Over a ring we group frequencies
by their exact denominator.

\begin{lem}\label{lem:line}
On $(\Z/K\Z)^2$ take the Fourier transform
$\widehat f(h,k)=K^{-2}\sum_{s,v} f(s,v)\e_K(-hs-kv)$.
Assume it vanishes at frequencies of conductor
$K/(K,h,k)<D$. Put
\[
  \cL f(t,u)=\frac{\ind_{(t,u,K)=1}}{K}
             \sum_{\substack{s,v\bmod K\\su-tv\equiv a\bmod K}}
                                    f(s,v).
\]
Then
\begin{equation}\label{eq:line}
    \frac1{K^2}\sum_{t,u\bmod K}|\cL f(t,u)|^2
      \le \frac{|a|\tau(K)}D\,\frac1{K^2}\sum_{s,v\bmod K}|f(s,v)|^2 .
\end{equation}
\end{lem}

\begin{proof}
For $(t,u,K)=1$ the line has $K$ points and
\[
     \cL f(t,u)=\sum_{b\bmod K}\e_K(-ab)\widehat f(-bu,bt).
\]
Group by $h=K/(K,b)$, writing $b=(K/h)c$ with
$(c,h)=1$. This is also the conductor of $(-bu,bt)$.
Cauchy over $h$ costs $\tau(K)$. For one $h$ the
normalised sum over $(t,u)$ is at most the sum over
primitive pairs modulo $h$ divided by $h^2$, since each
pair has at most $(K/h)^2$ lifts.

Group the primitive vectors $(-u,t)\bmod h$ into orbits
under multiplication by units. The action is free by
B\'ezout. For an orbit representative $w$, change the
frequency variable by the scalar in the orbit, and let
$z$ denote its inverse. The contribution before division
by $h^2$ is
\[
   \indc_{z\bmod h}
      \left|\indc_{c\bmod h}\e_h(-acz)\widehat f((K/h)cw)\right|^2
       \le h(a,h)\indc_{c\bmod h}|\widehat f((K/h)cw)|^2,
\]
where stars select units. This follows by adding the other
$z$ and using orthogonality, since multiplication by $a$
has fibres of size at most $(a,h)$. Each frequency of
conductor $h$ occurs once on the right when we sum over
the orbits. Divide by $h^2$, use $h\ge D$, and apply
Parseval. This includes $h=1$ when it occurs.
\end{proof}

\subsect{The first row}
For a pair in \eqref{eq:goal}, put $K=dE$.
Define the periodic functions on the rows by
\begin{align*}
 f_1(s,v)&=\beta\big((rv+js)/\ell_2\big)
           \overline{\beta\big((r'v+j's)/\ell'_2\big)},\\
 f_2(t,u)&=\overline{\beta\big((ru+kt)/\ell_1\big)}
                        \beta\big((r'u+k't)/\ell'_1\big).
\end{align*}
We write $\beta(m)=\beta_m$, and take the divisions
modulo $d$. Every frequency of $f_1$ modulo $d$ is
\[
             c(j,r)-c'(j',r')\pmod d,\qquad
                          (c,d)=(c',d)=1.
\]
If its conductor is $h$, multiplication by $h$ followed
by taking the determinant with $(j',r')$ shows
$d\mid h\Delta$. Hence $h\ge d/|\Delta|$.
The lift to modulus $K$ preserves this conductor.
Multiplication by any function of $(s,v)\bmod E$ can
reduce it by a factor at most $E$. Indeed the original
conductor divides $E$ times the new conductor.

\subsect{The determinant and the congruence tests}
Let $W(A)$ denote $f_1(s,v)f_2(t,u)$ times the tests
modulo $E$ of Section~\ref{sec:amplification}, including
$(a,t)=1$. Every integer matrix $A$ in the sum admits
a unique expression
\begin{equation}\label{eq:hnf}
       A=\gamma B_i,\qquad
       B_i=\begin{pmatrix}1&i\\0&a\end{pmatrix},\qquad
       0\le i<|a|,\qquad\gamma\in\Sl(\Z).
\end{equation}
Indeed, complete the primitive first column to a basis
of determinant one. In that basis the second column
has second coordinate $a$, and the first coordinate is
well defined modulo $|a|$. This works for either sign of $a$.

\begin{lem}\label{lem:finite}
For each $i$ in \eqref{eq:hnf},
\[
  \left|\EE_{\gamma\in\Sl(\Z/K\Z)} W(\gamma B_i)\right|
     \ll X^{o(1)} |a|^{3/2} E^{5/2}\sqrt{|\Delta|/d}.
\]
\end{lem}

\begin{proof}
Fix a primitive first column modulo $K$. Its $K$
completions to determinant one differ by multiples of
that column. Multiplication by $B_i$ therefore gives,
with multiplicity $|a|$, all second columns of determinant
$a$ congruent to $i$ times the first column modulo
$|a|$. Here $|a|\mid E\mid K$. This last congruence is
another test modulo $E$.

The order of $\Sl(\Z/K\Z)$ is
$K^3\prod_{p\mid K}(1-p^{-2})\gg K^3$ by the same
column count. On the support $(a,t)=1$, every solution
of $su-tv\equiv a\bmod K$ has
$(s,t,K)=(u,t,K)=1$. Thus one can first sum on the line
of Lemma~\ref{lem:line}, with no extra primitivity test.
Fix $(s,v)\bmod E$ and place all the remaining tests in
the second row. The restricted $f_1$ has conductor
at least $d/(E|\Delta|)$ in the sense of the lemma.
Cauchy over $(t,u)$ and \eqref{eq:line} give
$X^{o(1)}(|a|E|\Delta|/d)^{1/2}$ after division by $K^3$.
Multiplication by the fibre size $|a|$ and summation
over the $E^2$ classes prove the assertion.
\end{proof}

%% file: returns.tex
\section{Counting matrices that preserve a weight}\label{sec:returns}

We next explain the exponent of $|U_d|$ in
\eqref{eq:transfer}. Write $\Gamma=\Sl(\Z)$,
$G=\Sl(\R)$, and use the Euclidean operator norm $\|g\|$
of a matrix. In this group $\|g^{-1}\|=\|g\|$.
Write $\Gamma(E)$ for the kernel of reduction modulo $E$.
Let
\[
  \Lambda_0=\left\{\gamma\in\Gamma:
         \gamma\equiv\begin{pmatrix}z&0\\0&z^{-1}\end{pmatrix}
              \bmod d,\ z\in U_d\right\},
       \qquad \Lambda=\Lambda_0\cap\Gamma(E).
\]
Since $\beta(zm)$ is a scalar of modulus one times $\beta(m)$,
the two factors in $f_1$ compensate under multiplication
of the first row by $z$. The same holds for $f_2$ with
$z^{-1}$. Hence $\gamma\mapsto W(\gamma B_i)$ is
left $\Lambda$-invariant. This accounts for both copies
of the table on each row.

Let $T=T_d=\sqrt{d^3/|U_d|}$. We have
\begin{equation}\label{eq:index}
                   I=[\Gamma:\Lambda]\le T^2 E^3.
\end{equation}
Indeed, reduction onto $\Sl(\Z/q\Z)$ is surjective at
every $q$. Over each prime power the first column has
a unit entry, so elementary operations reduce a matrix
to a diagonal of determinant one. Such diagonals are
products of elementary matrices, as seen by writing
\[
   \begin{pmatrix}0&z\\-z^{-1}&0\end{pmatrix}
       =\begin{pmatrix}1&z\\0&1\end{pmatrix}
        \begin{pmatrix}1&0\\-z^{-1}&1\end{pmatrix}
        \begin{pmatrix}1&z\\0&1\end{pmatrix}.
\]
The Chinese remainder theorem allows each operation at
one prime power at a time. Now use the order formula
of Lemma~\ref{lem:finite} and the product bound for the
index of an intersection. The average of $W(\gamma B_i)$
over $\Lambda\backslash\Gamma$ equals the average in
that lemma, since $\Gamma(K)\subset\Lambda$.

\begin{lem}\label{lem:returns}
For each fixed $C\ge1$ and $1\le T\le Y$ as above,
\begin{equation}\label{eq:returns}
       \sum_{\substack{\gamma\in\Lambda\\\|\gamma\|\le CT^2}}
                         \|\gamma\|^{-1}\ll_C Y^{o(1)} .
\end{equation}
\end{lem}

\begin{proof}
It suffices to count elements of $\Lambda_0$ up to norm
$Z$ for $1\le Z\le CT^2$. Write the entries as
$\left(\begin{smallmatrix}a_0&b_0\\c_0&d_0\end{smallmatrix}\right)$.
If $Z\le d^2$, choose $b_0,c_0$ divisible by $d$.
Unless $1+b_0c_0=0$, the divisor bound gives a total of
at most
\[
                (1+Z/d)^2 Y^{o(1)}\ll ZY^{o(1)}.
\]
The exceptional case forces $d=1$ and costs $O(1+Z)$.

If $Z>d^2$, choose $a_0$ in the $|U_d|$ classes and
then $d_0$ by $a_0d_0\equiv1\bmod d^2$. This stronger
congruence follows from $d^2\mid b_0 c_0$. For
$a_0d_0\ne1$, the count is at most
\[
       |U_d|(1+Z/d)(1+Z/d^2)Y^{o(1)}
                \ll_C ZY^{o(1)}
\]
since $Z\le C d^3/|U_d|$. If $a_0d_0=1$, the cost is
$O(1+Z/d)$. Dyadic summation proves \eqref{eq:returns}.
\end{proof}

For the trivial group $U_d$ the count at $Z>d^2$
is the familiar trace restriction for the principal
congruence subgroup \cite[Section 2.4]{GKdensity}.
For all units $U_d$, the first count already reaches
$Z=d^2$. The two estimates meet at this point for every
subgroup, without restrictions on the prime powers in $d$.

%% file: mixing.tex
\section{From finite averages to integer matrices}\label{sec:mixing}

The return bound lets us use mixing after spending only
a factor $T$ of the available matrix norm $Y$.
In this section let $\Lambda$ be any congruence subgroup
of index $I$ satisfying \eqref{eq:returns} for
$1\le T\le Y$. For a measurable function $F$ on $G$,
bounded by one and supported on $\|g\|\asymp Y$, put
\[
  \omega_h(F)=\frac{1}{Y^2}\sum_{\gamma\in\Gamma}
    \sup_{\|x-1\|,\|y-1\|\le h}|F(x\gamma y)-F(\gamma)|.
\]
This measures the effect of translation only at
integer matrices.

\begin{prop}\label{prop:mix}
Let $w$ be a function on $\Lambda\backslash\Gamma$
bounded by one and of mean zero. For $0<h<h_0$, with
$h_0$ an absolute constant small enough, one has
\begin{equation}\label{eq:mix}
 \frac1{Y^2}\left|\sum_{\gamma\in\Gamma}w(\gamma)F(\gamma)\right|
 \ll \omega_h(F)+h+
       Y^{o(1)}h^{-38}\frac{\sqrt I}{T}
                        (T/Y)^{1/3}.
\end{equation}
The constants may depend on the constants in the support
and in \eqref{eq:returns}.
\end{prop}

\begin{proof}
Use a fixed Haar measure and the induced measure on
$\Lambda\backslash G$, without division by the index.
For $\pi(g)f(x)=f(xg)$ write
$\cN(f)=\|f\|_2+\|\partial^3 f\|_2$ with $\partial$
differentiation along rotations on the right. Let
$a_r=\operatorname{diag}(r,r^{-1})$. For smooth vectors,
with $f_2$ orthogonal to the constants, we use
\begin{equation}\label{eq:coeff}
 |\langle\pi(a_r)f_1,f_2\rangle|\ll
           r^{-1/3}\cN(f_1)\cN(f_2)\qquad(r>0).
\end{equation}
The constant is uniform in the subgroup.
On the orthogonal complement of the constants there is
no nonzero vector fixed by $G$, since $G$ acts transitively
on the quotient. Projecting $f_1$ there preserves the
pairing and does not increase $\cN(f_1)$.
Apply Matheus \cite[Theorem 4]{Matheus} at time
$\log r$ for $r\ge\exp(1)$. The Casimir spectrum
in $(-1/4,0)$ corresponds to the spherical complementary
series, as in the discussion before
\cite[Corollary 2.1]{Matheus}. By Selberg's $3/16$
theorem \cite{Sel} that spectrum lies at or below
$-3/16$ in the negative convention of \cite{Matheus}.
The time factor is thus at most $r^{-1/2}\log r$,
with uniformly bounded constants. Smaller $r$ follow
by unitarity. We use the estimate for general smooth
vectors because our functions depend on both row directions.

\subsect{Two periodisations}
Let $\psi$ be a nonnegative smooth function of integral
one supported at distance at most $h/4$ from the identity,
with derivatives of order $j$ bounded by $O_j(h^{-3-j})$.
Define
\[
    f(x)=\sum_{\gamma\in\Gamma}\psi(\gamma^{-1}x)w(\gamma),
    \qquad e(x)=\sum_{\gamma\in\Lambda}\psi(\gamma^{-1}x).
\]
The support pieces at distinct lattice points are disjoint.
On $\Lambda\backslash G$ we have $\int f=0$, $\|e\|_1=1$
and
\[
  \cN(f)\ll\sqrt I\, h^{-9/2},\qquad \|f\|_\infty\ll h^{-3}.
\]
First derivatives under right translation satisfy
$\|Df\|_\infty\ll h^{-4}$ and $\|De\|_1\ll h^{-1}$ for
each fixed direction.
Put $C(g)=\int_{\Lambda\backslash G} e(x) f(xg)\,\dd x$.
Unfolding the first periodisation in this integral and
then changing variables $y=\gamma^{-1}xg$ gives
\[
  \int_G F(g)C(g)\,\dd g=
   \sum_{\gamma\in\Gamma}w(\gamma)
       \int_{G^2}\psi(x)\psi(y)F(x^{-1}\gamma y)\,\dd x\,\dd y .
\]
This differs from the sum in \eqref{eq:mix} before
division by $Y^2$ by at most $Y^2\omega_h(F)$.

\subsect{Splitting the dilation}
For $g$ on the support of $F$, write
$g^{-1}=k_1 a_R a_T k_2$ by the Cartan decomposition,
with rotations $k_i$ and $R\asymp Y/T$.
We have $C(g)=\langle \pi(g^{-1})e,\overline f\rangle$
with the inner product linear in the first variable.
Insert a matrix $z$ between $a_R$ and $a_T$ and
average with a smooth probability density $p_\rho(z)$
supported within $\rho=h^5$ of the identity, with derivatives
$O_j(\rho^{-3-j})$ of order $j$.
To see the cost, write
$z=u_-(s)a_bu_+(t)$ with lower and upper unipotents
and $|s|+|b-1|+|t|\ll\rho$. Then
\[
       a_R z a_T=u_-(s/R^2)a_b\, a_{RT}\,u_+(t/T^2).
\]
Thus we have multiplied $g^{-1}$ on the two sides by
elements at distance $O(\rho)$ from the identity, since
$R\gg1$ and $T\ge1$. Moving the left multiplier to
$\overline f$ in the pairing, the $L^1$ and $L^\infty$
derivative bounds show that the cost in $C(g)$ is
$O(\rho h^{-4})=O(h)$. In particular this error has
no dependence on $I$. Explicitly, if the new group element
is $l g^{-1} r'$, then $\pi(r')$ acts on $e$ and
$\pi(l^{-1})$ acts on $\overline f$ in the pairing.

\subsect{The norm after the first dilation}
The vector to which we apply \eqref{eq:coeff} is
\[
             V=\int_G p_\rho(z)\pi(z a_T k_2)e\,\dd z .
\]
It is the periodisation under $\Lambda$ of
$v(x)=\int p_\rho(z)\psi(xz a_T k_2)\,\dd z$.
Derivatives under right translation of $x$ can be
placed on $p_\rho$ by changing $z$.
We have $\|x\|\ll T$ on the support. For each fixed $x$
the volume available to $z$ is $O(T^{-2})$.
Indeed, for two admissible elements $z_1,z_2$,
the matrix $a_T^{-1}z_1^{-1}z_2a_T$ is bounded, so the
lower left entry of $z_1^{-1}z_2$ is $O(T^{-2})$.
That entry is a local coordinate near the identity,
where the Haar density in the usual three coordinates
is bounded. We obtain
\begin{equation}\label{eq:point}
       |\partial^j v(x)|\ll h^{-3}\rho^{-6}T^{-2}\qquad(0\le j\le3).
\end{equation}

The set $\{\|x\|,\|\gamma x\|\le C T\}$ has volume
$\ll_C T^2/\|\gamma\|$ and is empty for $\|\gamma\|>C^2 T^2$.
To check the volume, use rotations to replace $\gamma$
by $a_{\|\gamma\|}$. The first row $y$ of $x$ then has
length $\ll_C T/\|\gamma\|$. Write the second as
$y^\perp/|y|^2+t y$, with $\det(y,y^\perp)=|y|^2$.
Haar measure is a constant multiple of $\dd y\,\dd t$:
in the ambient four entries, allowing determinant $u$
replaces $y^\perp$ by $u y^\perp$ and gives Jacobian one
in $(u,t)$ for fixed $y$. This measure on a determinant
fibre is invariant since the ambient volume and determinant
are invariant. Integrate the bound $O_C(T/|y|)$ for the
length in $t$. Taking $\gamma=1$ also gives volume
$O(Y^2)$ for the support of $F$ at scale $Y$.

Now unfold the squared norm of the periodisation of
$\partial^j v$. From \eqref{eq:point} and this overlap
estimate,
\[
 \|\partial^j V\|_2^2
   \ll h^{-6}\rho^{-12}T^{-2}
      \sum_{\substack{\gamma\in\Lambda\\\|\gamma\|\ll T^2}}
             \|\gamma\|^{-1}
   \ll Y^{o(1)}h^{-6}\rho^{-12}T^{-2}.
\]
Rotations preserve $\cN$. Applying \eqref{eq:coeff}
between $V$ and the rotation of $\overline f$ thus costs
$\ll Y^{o(1)}h^{-8}\rho^{-6}\sqrt I\, R^{-1/3}/T$.
Since $\rho=h^5$, integration over the support of $F$
proves \eqref{eq:mix}.
\end{proof}

%% file: application.tex
\section{The four forms on integer matrices}\label{sec:application}

We prove \eqref{eq:goal}. For each $i$ of \eqref{eq:hnf},
let $F_i(\gamma)$ impose the real interval conditions on
$A=\gamma B_i$. Thus $s,t\in(Y,2Y]$, $0<u\le t$, and
$n,n',m_1,m_2,m'_1,m'_2$ satisfy the bounds of their
respective intervals. Integrality of the six quantities is
part of $W$, so we impose only real inequalities here.
Then
\[
  \cE_g(z,z')=\sum_{0\le i<|a|}\sum_{\gamma\in\Gamma}
                           W(\gamma B_i)F_i(\gamma).
\]
The support of $F_i$ has $\|\gamma\|\asymp Y$, since
$v=(su-a)/t=O(Y)$ there, and the second column of
$\gamma$ is the second column of $A$ minus $i$ times
its first column, all divided by $a$. The number of integer matrices on
this support is $O(Y^2)$. In fact, for each primitive
first column of length $\asymp Y$ there are only $O(1)$
possible second columns.

\subsect{The mean}
By Lemma~\ref{lem:finite}, the contribution of the mean
of $W(\gamma B_i)$ summed over all $i$ is
\begin{equation}\label{eq:finiteend}
   \ll Y^2 X^{o(1)} |a|^{5/2} E^{5/2}\sqrt{|\Delta|/d}
           \ll Y^2 X^{-13.05\lambda+o(1)} .
\end{equation}
Indeed, by \eqref{eq:n}, \eqref{eq:jsize} and \eqref{eq:E},
$|\Delta|\ll X^{3.15\lambda}$ and $E\ll X^{6.125\lambda}$,
while $d\ge X^{60\lambda}$.

\subsect{Interval boundaries}
We claim that
\begin{equation}\label{eq:edges}
                 \omega_h(F_i)\ll |a|^2 h X^{2.1\lambda}+|a|/Y
                 \qquad(h|a|\ll 1).
\end{equation}
In counting the points near the boundary we cannot
assume the arithmetic restrictions in $W$, since we
have subtracted its mean.
Multiplying $\gamma$ on both sides by matrices at
distance $\le h$ from the identity moves the entries
of $A$ by $O(h|a|Y)$ near the support, since
$\|B_i\|\ll|a|$. Here $s,t\asymp Y$ and $|u|,|v|\ll Y$
when $h|a|$ is sufficiently small.

The two tests on $s,t$ have $O(Y(1+h|a|Y))$ possible
boundary points, by the first column count.
This argument also handles the two restrictions on $n,n'$.
At fixed $t$ a boundary on $s\ell_1-t\ell_2$ leaves an
interval of length $O(h|a|Y)$ for $s$ because the two primes
are comparable. For $0<u\le t$, hold $t$ fixed. For each
$u$ there are $O(|a|)$ choices of $s$ by
$su\equiv a\bmod t$ and $(u,t)\mid a$. The same count
applies to the test on $m_2$, but now the length of the
boundary interval in $u$ is
$\ll h|a|Y(1+|k|/|r|)\ll h|a|Y X^{2.1\lambda}$.
For $m_1$ fix $s$ and count $t$ given $v$ using
$tv\equiv-a\bmod s$. The other two forms have identical
bounds. Dividing by $Y^2$ proves \eqref{eq:edges}.

\subsect{The centred count}
Take $h=X^{-15\lambda}$. We have
\[
 Y=Q/g\gg X^{1-1.075\lambda},\qquad
 T=T_d\le X^{1-1800\lambda},\qquad
 I\le T^2 E^3.
\]
Use Proposition~\ref{prop:mix} with the centred weight
$W(\gamma B_i)$, rescaled by a factor $X^{o(1)}$ to be
bounded by one. The return hypothesis is
Lemma~\ref{lem:returns}. Summing the last term of \eqref{eq:mix} over $i$ costs
\[
 \ll X^{o(1)} |a|h^{-38} E^{3/2}(T/Y)^{1/3}
 \ll X^{-20\lambda+o(1)} ,
\]
since $1/40+38\cdot15+1.5\cdot6.125-(1800-1.075)/3<-20$.
Also $\sum_i(\omega_h(F_i)+h)\ll X^{(-15+2.1+3/40)\lambda}$.
Combining these estimates with \eqref{eq:finiteend}
proves \eqref{eq:goal}.

Finally \eqref{eq:result}, the count of pairs and
$\sum_g Y^2\ll Q^2$ give
\[
   \frac{|S|^4}{x^4}
    \ll X^{(8/40-1)\lambda+o(1)}
         +X^{(8/40-4+14.5-12)\lambda+o(1)} .
\]
The exponents in units of $\lambda$ are $-0.8$ and
$-1.3$. Taking the fourth root proves
Proposition~\ref{prop:high} and completes the proofs of the distribution results.

\subsect{The remaining restriction}
If one gives every $m\in I_M$ its own entry in the table,
then $P$ has order $M$ and in general the only symmetry
is $1$. The parameter $T$ in the mixing argument can then
be of order $M^{3/2}$, far above the available norm $Y$.
In particular, improving the decay exponent in
\eqref{eq:coeff} alone would still leave this difficulty.
The reduction \eqref{eq:result} uses no periodicity.
It is the estimate of the resulting four forms that
needs additional information about the weight.

%% file: references.tex
\subsect{Acknowledgement}
I thank Runbo Li for suggesting that I study balanced bilinear
sums in a fixed residue class beyond the square-root level,
without restrictions on the factorization of the modulus.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature searches, code
and internal reviews. The supplement \texttt{PeriodicRows.lean}
checks the identities in \eqref{eq:lift}, the equivalence
used to impose \eqref{eq:last}, the divisibility in the
proportional case, a frequency divisibility argument, two
matrix identities and selected exponent inequalities.
Separate finite tests checked periodic projections,
the multiplicities in Lemma~\ref{lem:finite}, the
factorisation in \eqref{eq:crt} and arithmetic identities
in the amplification. Further tests compared both sets of
solutions under the change of variables and evaluated line
norms for small rings. These checks do not establish the
analytic estimates. The proofs are proposed arguments.
No part is claimed to have been verified and understood by a human.